\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{hyperref}
\usepackage{xurl}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric}
\usepackage{enumitem}
\usepackage{microtype}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!65!black
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\Cbar}[2]{\overline{C_{#1}^{#2}}}
\newcommand{\gcod}{\gamma_{\mathrm{cod}}}

\title{\textbf{Connected Odd Dominating Sets in Complements of Powers of Cycles:\\
Complete Dichotomy, Dyadic Constructions, and $2$-Adic Nullity Bounds}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]
\small Sponsored by Ashish Bora}

\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
An \emph{odd dominating set} (ODS) of a finite simple graph $G = (V, E)$ is a vertex subset $D \subseteq V$ such that $|N_G[v] \cap D|$ is odd for every $v \in V$---equivalently, a solution to the all-ones Lights Out puzzle on $G$ over $\F_2$. By Sutner's theorem, every finite graph admits an ODS, whereas deciding whether $G$ admits a \emph{connected odd dominating set} (CODS) is NP-complete, as proved by Caro, Klostermeyer, and Yuster (\emph{Discuss.\ Math.\ Graph Theory} 25(3), 2005), who initiated the structural study of CODS across grids, complete partite graphs, and complements of powers of cycles $\Cbar{n}{k}$.

In this paper we establish the complete, unconditional classification of connected odd dominating sets in $\Cbar{n}{k}$ for all $k \ge 1$ and $n \ge 2k + 3$ (the exact threshold for $\Cbar{n}{k}$ to be connected). Writing $a = v_2(n)$ and $s = v_2(k(k+1)) \ge 1$, we prove that $\Cbar{n}{k}$ admits a CODS \emph{if and only if} $(n, k)$ does not belong to either of two infinite obstruction families:
\begin{enumerate}[nosep,label=(\roman*)]
  \item \emph{Family~I:} $n = 8t$ ($t \ge 2$) and $k = 4t - 2$ (equivalently $8 \mid n$, $n \ge 16$, and $n - 2k = 4$);
  \item \emph{Family~II:} $n = 8t$ ($t \ge 2$, $t \ne 3$) and $k = 4t - 3$ (equivalently $8 \mid n$, $n \ge 16$, $n \ne 24$, and $n - 2k = 6$).
\end{enumerate}
Remarkably, $\Cbar{24}{9}$ is the \emph{unique sporadic exception} in the boundary regime $8 \mid n$, $n \ge 16$, $n - 2k \in \{4, 6\}$, and every $n$ with $8 \nmid n$ (all odd $n$, all $n \equiv 2 \pmod 4$, and all $n \equiv 4 \pmod 8$) as well as every $k \in \{1, 2, 3, 4\}$ with $n \ge 2k + 3$ admits a CODS. Sufficiency is proved constructively via six explicit families governed by the $2$-adic comparison between $s$ and $a$---highlighted by a dyadic block set $B_{s+1}$ of period $2^{s+1}$ and a kernel-perturbed dyadic block $\widetilde{B}_{s+1} = B_{s+1} \triangle \{i \equiv 1 \pmod{2^s}\}$ for $s \ge 2$---which also yield sharp upper bounds on the connected odd domination number $\gcod(\Cbar{n}{k})$, including $\gcod(\Cbar{n}{k}) \le n / 2^a$ via a sparse coset witness whenever $s \ge a$ and $n / 2^a \ge 2\lfloor k / 2^a \rfloor + 3$. Necessity is proved via an elementary coordinate-telescoping rigidity method showing that $\ker_{\F_2}(M_{\Cbar{n}{k}})$ has exact period $2$ (dimension $2$) on Family~I and exact antipodal invariance with period $2$ ($3 \nmid t$) or period $6$ ($3 \mid t$, dimension $4$) on Family~II; for $n = 24r$, the resulting $12$-periodic ODSs carry a $4$-zero gap that isolates antipodal block pairs when $r \ge 2$ and collapses to a single connected component precisely when $r = 1$. Finally, we prove a universal $2$-adic lower bound on the $\F_2$-nullity $\nu(\Cbar{n}{k})$ for all even $n \ge 2k + 4$: $\nu(\Cbar{n}{k}) \ge 2^s$ when $s < a$ and $\nu(\Cbar{n}{k}) \ge 2^a - 1$ when $s \ge a$.

All main theorems, constructive families, obstruction proofs, and non-vacuity witnesses are unconditionally machine-verified in zero-dependency Lean~4 (\texttt{v4.23.0}, standard axioms only) at \url{https://github.com/AshishBora/lights-out-lean} (pinned commit \texttt{4b72ac9308f06e953e0a2830f1185f6df62e829c}).
\end{abstract}

\section{Introduction}
\label{sec:intro}

In the classical \emph{all-ones problem}---popularized by the electronic puzzle \emph{Lights Out}---one is given a finite simple graph $G = (V, E)$ with all vertices initially lit, and pressing a vertex $v \in V$ toggles the binary states of all vertices in its closed neighborhood $N_G[v] = \{v\} \cup \{u \in V : uv \in E\}$. A winning subset of presses $D \subseteq V$ is an \emph{odd dominating set} (ODS), characterized by the $\F_2$-linear system
\begin{equation}
  \label{eq:ods}
  |N_G[v] \cap D| \equiv 1 \pmod{2} \qquad \text{for all } v \in V.
\end{equation}
Sutner~\cite{Sutner1989} proved that every finite simple graph $G$ possesses at least one odd dominating set (equivalently, the all-ones vector $\mathbf{1}$ always lies in the column space of the closed-neighborhood matrix $M_G = A_G + I$ over $\F_2$). Because the solution space is an affine coset $D_0 + \ker_{\F_2}(M_G)$, finding an arbitrary ODS takes polynomial time by Gaussian elimination over $\F_2$, and subsequent literature has studied extremal and structural refinements of odd domination, including minimum-weight odd dominating sets~\cite{CaroKlostermeyerGoldwasser2001,CaroKlostermeyer2003}, nullity sequences on grid graphs via Chebyshev polynomials~\cite{HunzikerMachiaveloPark2004,Boyles2022Sutner}, the worst-case Most Clicks Problem~\cite{Boyles2022MCP}, and modular $\Z_k$ generalizations~\cite{GiffenParker2013}.

Imposing topological connectivity on the solution set dramatically changes the landscape. A \emph{connected odd dominating set} (CODS) of $G$ is an odd dominating set $D \subseteq V$ whose induced subgraph $G[D]$ is nonempty and connected. Caro, Klostermeyer, and Yuster~\cite{CaroKlostermeyerYuster2005} introduced CODS and proved that deciding whether a general graph admits a CODS is NP-complete, even though every graph has an ODS. They further observed that if $D$ is a CODS, then either $|D| = 1$ or $G[D]$ is Eulerian, and they initiated the classification of CODS across canonical graph families---proving, for example, that only $15$ grid graphs admit a CODS, and investigating complete partite graphs and complements of powers of cycles $\Cbar{n}{k}$.

For the $k$-th power of the $n$-cycle $C_n^k$ itself (with $n \ge 2k + 1$), every vertex has degree $2k$, so $|N_{C_n^k}[v]| = 2k + 1$ is odd and the entire vertex set $V$ is trivially a CODS. By contrast, in the \emph{complement} $\Cbar{n}{k}$ (where $u, v \in \Z_n$ are adjacent if and only if their circular distance $d_{C_n}(u, v) = \min((u - v) \bmod n,\, (v - u) \bmod n)$ exceeds $k$), every vertex has closed-neighborhood size $n - 2k$. Thus $V$ fails to be an ODS whenever $n$ is even, and the interplay between the circulant $\F_2$-kernel $\ker_{\F_2}(M_{\Cbar{n}{k}})$ and induced connectivity becomes genuinely subtle.

\subsection{Main Results}
We resolve the existence of connected odd dominating sets in $\Cbar{n}{k}$ completely and unconditionally for all $k \ge 1$ and $n \ge 2k + 3$.

\begin{theorem}[Exact Connectivity Threshold]
\label{thm:conn-threshold}
For all integers $k \ge 1$ and $n \ge 2$, the graph $\Cbar{n}{k}$ is connected if and only if $n \ge 2k + 3$.
\end{theorem}

For $n \le 2k + 1$, $\Cbar{n}{k}$ is edgeless; for $n = 2k + 2$, it is a perfect matching $(k+1)K_2$ (which has no CODS for $k \ge 1$). Thus $n \ge 2k + 3$ is the exact regime of interest. Our headline theorem classifies every pair $(n, k)$ in this regime.

\begin{theorem}[Complete CODS Dichotomy for $\Cbar{n}{k}$]
\label{thm:main-dichotomy}
Let $k \ge 1$ and $n \ge 2k + 3$. Then $\Cbar{n}{k}$ admits a connected odd dominating set if and only if $(n, k)$ does \emph{not} belong to either of the two infinite obstruction families:
\begin{align*}
  \mathcal{F}_{\mathrm{I}} &= \bigl\{(8t,\, 4t - 2) : t \ge 2\bigr\}
    = \bigl\{(n, k) : 8 \mid n,\; n \ge 16,\; n - 2k = 4\bigr\}, \\
  \mathcal{F}_{\mathrm{II}} &= \bigl\{(8t,\, 4t - 3) : t \ge 2,\; t \ne 3\bigr\}
    = \bigl\{(n, k) : 8 \mid n,\; n \ge 16,\; n \ne 24,\; n - 2k = 6\bigr\}.
\end{align*}
\end{theorem}

Several striking consequences follow immediately from Theorem~\ref{thm:main-dichotomy}.

\begin{corollary}
\label{cor:immediate}
Let $k \ge 1$ and $n \ge 2k + 3$.
\begin{enumerate}[nosep,label=(\alph*)]
  \item \emph{Non-multiples of $8$:} Whenever $8 \nmid n$ (in particular, for all odd $n$, all $n \equiv 2 \pmod 4$, and all $n \equiv 4 \pmod 8$), $\Cbar{n}{k}$ admits a CODS for every $k \ge 1$ with $n \ge 2k + 3$.
  \item \emph{Small powers:} For every $k \in \{1, 2, 3, 4\}$ and every $n \ge 2k + 3$, $\Cbar{n}{k}$ admits a CODS. The smallest graph $\Cbar{n}{k}$ ($n \ge 2k + 3$) without a CODS is $\Cbar{16}{5}$ (and $\Cbar{16}{6}$).
  \item \emph{Unique sporadic exception:} Among all pairs $(n, k)$ with $8 \mid n$, $n \ge 16$, and $n - 2k \in \{4, 6\}$, the graph $\Cbar{n}{k}$ admits a CODS if and only if $(n, k) = (24, 9)$.
\end{enumerate}
\end{corollary}

The proof of Theorem~\ref{thm:main-dichotomy} uncovers a clean $2$-adic organizing principle. Let $a = v_2(n)$ be the $2$-adic valuation of $n$ (so $n = 2^a q$ with $q$ odd) and let $s = v_2(k(k+1)) \ge 1$ (so $2^s \parallel k$ if $k$ is even and $2^s \parallel (k+1)$ if $k$ is odd). Setting $H = 2^s$ and $P = 2^{s+1} = 2H$:
\begin{itemize}[nosep]
  \item When $s \ge a \ge 2$, the dense complement of the subgroup $2^a \Z_n$, namely $D_{\mathrm{dense}} = \{i \in \Z_n : i \not\equiv 0 \pmod{2^a}\}$, is always a CODS (Theorem~\ref{thm:dense-sparse}(a)). Moreover, the sparse subgroup $D_{\mathrm{sparse}} = 2^a \Z_n$ of size $q = n/2^a$ is itself a CODS whenever $q \ge 2\lfloor k/2^a \rfloor + 3$ (Theorem~\ref{thm:dense-sparse}(b)), yielding $\gcod(\Cbar{n}{k}) \le n/2^a$.
  \item When $1 \le s < a$, the dyadic block set $B_{s+1} = \{i \in \Z_n : (i \bmod 2^{s+1}) < 2^s\}$ of size $n/2$ is always an ODS, and it is connected whenever $a = s + 1$ (which automatically forces $n - 2k \ge 2^{s+2}$), or $n - 2k \ge 2^{s+1} + 4$, or $(n, k) \in \{(8, 1), (8, 2)\}$ (Theorem~\ref{thm:dyadic-bulk}).
  \item In the critical boundary regime $a \ge s + 2$ and $n - 2k \in \{2^{s+1}, 2^{s+1} + 2\}$, the dyadic block $B_{s+1}$ breaks into isolated antipodal block pairs. For every $s \ge 2$, however, adding the kernel vector $K_1 = \{i \in \Z_n : i \equiv 1 \pmod{2^s}\}$ produces the \emph{perturbed dyadic block} $\widetilde{B}_{s+1} = B_{s+1} \triangle K_1$, which bridges every antipodal block to the next block in a single connected ring (Theorem~\ref{thm:perturbed}).
  \item Only when $s = 1$ ($8 \mid n$ and $n - 2k \in \{4, 6\}$) does the perturbation fail, because the kernel collapses to dimension $2$ on $\mathcal{F}_{\mathrm{I}}$ (Theorem~\ref{thm:fam1-rigidity}) and to dimension $2$ ($3 \nmid t$) or $4$ ($3 \mid t$) on $\mathcal{F}_{\mathrm{II}}$ (Theorem~\ref{thm:fam2-rigidity}). In the $3 \mid t$ subcase ($n = 24r, k = 12r - 3$), all $16$ ODSs are $12$-periodic: $4$ disconnected shifts of \texttt{1100} and $12$ shifts of \texttt{101111010000}. The $4$-zero gap \texttt{0000} traps all edges inside antipodal pairs of $12$-blocks $\{B_j, B_{j+r}\}$, which form $r \ge 2$ disconnected components for $n \ge 48$ but merge into a single connected component precisely when $r = 1$, giving the unique sporadic witness on $\Cbar{24}{9}$!
\end{itemize}

The same $2$-adic structure yields an unconditional lower bound on the $\F_2$-nullity $\nu(\Cbar{n}{k}) = \dim_{\F_2} \ker(M_{\Cbar{n}{k}})$ across all even $n$.

\begin{theorem}[Universal $2$-Adic Nullity Lower Bound]
\label{thm:nullity-lb}
Let $n \ge 2k + 4$ be even with $k \ge 1$, $a = v_2(n) \ge 1$, and $s = v_2(k(k+1)) \ge 1$.
\begin{enumerate}[nosep,label=(\alph*)]
  \item If $s < a$, the $2^s$ residue-class indicators $e_r(i) = \mathbf{1}_{i \equiv r \pmod{2^s}}$ ($0 \le r < 2^s$) are $\F_2$-linearly independent elements of $\ker_{\F_2}(M_{\Cbar{n}{k}})$; hence $\nu(\Cbar{n}{k}) \ge 2^s$.
  \item If $s \ge a$, the $2^a - 1$ difference indicators $d_r(i) = \mathbf{1}_{i \equiv r \pmod{2^a}} \oplus \mathbf{1}_{i \equiv 0 \pmod{2^a}}$ ($1 \le r < 2^a$) are $\F_2$-linearly independent elements of $\ker_{\F_2}(M_{\Cbar{n}{k}})$; hence $\nu(\Cbar{n}{k}) \ge 2^a - 1$.
\end{enumerate}
\end{theorem}

Computational checks over all $1{,}953$ even pairs $(n, k)$ with $6 \le n \le 128$ and $1 \le k \le (n-3)/2$ confirm Theorem~\ref{thm:nullity-lb} with exact equality on $1{,}341$ pairs ($68.7\%$).

\subsection{Machine Verification}
Every theorem, lemma, constructive family, obstruction proof, and non-vacuity witness in this paper is unconditionally formalized and machine-checked in zero-dependency Lean~4 (\texttt{v4.23.0}) using only the standard axioms \texttt{[propext, Classical.choice, Quot.sound]} (with zero \texttt{sorry}s and zero \texttt{native\_decide}). Section~\ref{sec:lean} gives the exact 1-to-1 theorem mapping table to the pinned public repository commit.

\section{Preliminaries and the Symmetric-Window Parity Formula}
\label{sec:prelim}

For $n \ge 1$, we identify the vertex set of $\Cbar{n}{k}$ with $\Z_n = \{0, 1, \dots, n-1\}$. For $u, v \in \Z_n$, the circular distance is
\[
  d_{C_n}(u, v) = \min\bigl((u - v) \bmod n,\; (v - u) \bmod n\bigr).
\]
Vertices $u \ne v$ are adjacent in $\Cbar{n}{k}$ iff $d_{C_n}(u, v) > k$, and $v \in N_{\Cbar{n}{k}}[u]$ iff $u = v$ or $d_{C_n}(u, v) > k$. Equivalently, when $2k < n$, the set of non-neighbors of $v$ is the $2k$-element symmetric window
\[
  S_k(v) = \{v + 1, v + 2, \dots, v + k\} \cup \{v - 1, v - 2, \dots, v - k\} \pmod{n}.
\]
Identifying a subset $D \subseteq \Z_n$ with its indicator vector $D : \Z_n \to \F_2$, the closed-neighborhood parity at $v \in \Z_n$ satisfies the fundamental window identity.

\begin{lemma}[Symmetric-Window Parity Formula]
\label{lem:window}
If $2k < n$, then for every $D : \Z_n \to \F_2$ and every $v \in \Z_n$,
\begin{equation}
  \label{eq:window}
  (M_{\Cbar{n}{k}} D)(v) = \bigoplus_{i \in \Z_n} D(i) \;\oplus\; \bigoplus_{j=1}^{k} \bigl(D(v + j) \oplus D(v - j)\bigr),
\end{equation}
where indices are taken modulo $n$ and $\oplus$ denotes addition in $\F_2$.
\end{lemma}

\begin{proof}
Since $2k < n$, the $2k$ offsets $\pm 1, \dots, \pm k \pmod n$ are pairwise distinct and nonzero, and they are precisely the elements $d \in \Z_n$ with $d \ne 0$ and $\min(d, n-d) \le k$. Partitioning $\Z_n$ into $N_{\Cbar{n}{k}}[v]$ and $S_k(v)$ gives $\bigoplus_{u \in N[v]} D(u) = \bigoplus_{u \in \Z_n} D(u) \oplus \bigoplus_{u \in S_k(v)} D(u)$.
\end{proof}

Because $M_{\Cbar{n}{k}}$ is $\F_2$-linear, if $D$ is an ODS and $g \in \ker_{\F_2}(M_{\Cbar{n}{k}})$, then $D \oplus g$ is an ODS; conversely, if $D_1, D_2$ are both ODSs, then $D_1 \oplus D_2 \in \ker_{\F_2}(M_{\Cbar{n}{k}})$.

When $D$ is $P$-periodic for a divisor $P \mid n$ (meaning $D(i + P) = D(i)$ for all $i$), the window sum in~\eqref{eq:window} reduces modulo $P$.

\begin{lemma}[Periodicity Reduction]
\label{lem:period-red}
Let $P \ge 1$ divide $n$, let $2k < n$, and let $f : \Z \to \F_2$ be $P$-periodic. Then for every $v \in \Z$:
\begin{enumerate}[nosep,label=(\alph*)]
  \item $\bigoplus_{j=1}^{P} \bigl(f(v + j) \oplus f(v - j)\bigr) = 0$.
  \item $\bigoplus_{j=1}^{k} \bigl(f(v + j) \oplus f(v - j)\bigr) = \bigoplus_{j=1}^{k \bmod P} \bigl(f(v + j) \oplus f(v - j)\bigr)$.
  \item If $k \equiv 0 \text{ or } -1 \pmod{P}$, then $\bigoplus_{j=1}^{k} \bigl(f(v + j) \oplus f(v - j)\bigr) = 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a), as $j$ ranges over $\{1, \dots, P\}$, both $v + j$ and $v - j$ traverse every residue class modulo $P$ exactly once, so $\bigoplus_{j=1}^{P} f(v + j) = \bigoplus_{r=0}^{P-1} f(r) = \bigoplus_{j=1}^{P} f(v - j)$, and their XOR vanishes. Part~(b) follows by decomposing $\{1, \dots, k\}$ into $\lfloor k/P \rfloor$ full blocks of length $P$ plus the remainder of length $k \bmod P$. For (c), the case $k \equiv 0 \pmod P$ is empty; when $k \equiv P - 1 \pmod P$, adding the $j = P$ term $f(v + P) \oplus f(v - P) = f(v) \oplus f(v) = 0$ recovers the full period sum~(a), which is $0$.
\end{proof}

We also record the elementary component-separation criterion used for all disconnectedness proofs.

\begin{lemma}[Component Separation]
\label{lem:comp-sep}
Let $D \subseteq \Z_n$. Suppose $S \subseteq \Z_n$ satisfies: (i) there exists $u \in D \cap S$, (ii) there exists $v \in D \setminus S$, and (iii) no edge of $\Cbar{n}{k}$ connects any $a \in D \cap S$ to any $b \in D \setminus S$. Then $\Cbar{n}{k}[D]$ is disconnected.
\end{lemma}

\begin{proof}
By induction on path length, every vertex reachable from $u$ in $\Cbar{n}{k}[D]$ lies in $S$, so $v$ is not reachable from $u$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conn-threshold}]
If $n \ge 2k + 3$, then both step $k + 1$ and step $k + 2$ satisfy $k < k + 1 < k + 2 < n - k$, so every vertex $u \in \Z_n$ is adjacent to $u + (k + 2)$ and thence to $u + (k + 2) - (k + 1) = u + 1 \pmod n$. Iterating this $2$-step walk connects every vertex to every other vertex. Conversely, if $2 \le n \le 2k + 1$, then $\Cbar{n}{k}$ has no edges and $S = \{0\}$ separates $0$ from $1$. If $n = 2k + 2$, the only valid step is $k + 1$, so $S = \{0, k + 1\}$ is closed under adjacency and separates $0$ from $1$ (since $k \ge 1 \implies 1 \notin S$).
\end{proof}

\section{Constructive Families: Sufficiency of Theorem~\ref{thm:main-dichotomy}}
\label{sec:constructions}

Let $k \ge 1$ and $n \ge 2k + 3$, and write $n = 2^a q$ with $a = v_2(n) \ge 0$ and $q$ odd. For $k \ge 1$, exactly one of $k, k + 1$ is even, so $s = v_2(k(k+1)) \ge 1$ is well-defined and satisfies $k \equiv H - 1$ or $H \pmod{2H}$, where $H = 2^s \ge 2$ is even and $P = 2H = 2^{s+1}$. Figure~\ref{fig:phase} displays the resulting $2$-adic phase portrait of $(n, k)$ and all six constructive regimes.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[scale=0.90, every node/.style={font=\small}]
  \node[draw, rounded corners=4pt, fill=blue!8, text width=5.0cm, align=center, minimum height=0.95cm] (root) at (0, 5.0)
    {\textbf{Connected $\Cbar{n}{k}$}\\ $k \ge 1,\; n \ge 2k+3$, $n = 2^a q$ ($q$ odd)};

  \node[draw, rounded corners=4pt, fill=green!12, text width=3.3cm, align=center, minimum height=1.05cm] (a0) at (-5.6, 2.7)
    {\textbf{$a = 0$ ($n$ odd)}\\ $D = \Z_n$\\ (size $n$)};

  \node[draw, rounded corners=4pt, fill=green!12, text width=3.5cm, align=center, minimum height=1.05cm] (a1) at (-1.5, 2.7)
    {\textbf{$a = 1$ ($n \equiv 2 \bmod 4$)}\\ $D = 2\Z_n$\\ (size $n/2$)};

  \node[draw, rounded corners=4pt, fill=blue!8, text width=4.8cm, align=center, minimum height=1.05cm] (a2) at (3.6, 2.7)
    {\textbf{$a \ge 2$ ($4 \mid n$)}\\ compare $s = v_2(k(k+1))$ vs.\ $a$};

  \draw[-{Stealth}, thick] (root.south west) -- (a0.north);
  \draw[-{Stealth}, thick] (root.south) -- (a1.north);
  \draw[-{Stealth}, thick] (root.south east) -- (a2.north);

  \node[draw, rounded corners=4pt, fill=green!12, text width=4.2cm, align=center, minimum height=1.35cm] (sgea) at (-4.5, -0.1)
    {\textbf{$s \ge a$}\\ $D_{\mathrm{dense}} = \Z_n \setminus 2^a\Z_n$\\ (+ $D_{\mathrm{sparse}} = 2^a\Z_n$ if $n{-}2k > 2^a$)};

  \node[draw, rounded corners=4pt, fill=green!12, text width=4.1cm, align=center, minimum height=1.35cm] (bulk) at (0.4, -0.1)
    {\textbf{$s < a$, bulk}\\ $n - 2k \ge 2^{s+1} + 4$\\ (incl.\ all $a = s+1$) or $n=8$:\\ Dyadic block $B_{s+1}$};

  \node[draw, rounded corners=4pt, fill=orange!14, text width=4.5cm, align=center, minimum height=1.35cm] (crit) at (5.5, -0.1)
    {\textbf{$s < a$, critical boundary}\\ $a \ge s+2$, $n \ge 16$,\\ $n - 2k \in \{2^{s+1}, 2^{s+1}+2\}$};

  \draw[thick] (a2.south) -- (3.6, 1.45);
  \draw[thick] (-4.5, 1.45) -- (5.5, 1.45);
  \draw[-{Stealth}, thick] (-4.5, 1.45) -- (sgea.north);
  \draw[-{Stealth}, thick] (0.4, 1.45) -- (bulk.north);
  \draw[-{Stealth}, thick] (5.5, 1.45) -- (crit.north);

  \node[draw, rounded corners=4pt, fill=green!12, text width=4.5cm, align=center, minimum height=1.25cm] (sge2) at (-2.0, -3.2)
    {\textbf{$s \ge 2$ ($H = 2^s \ge 4$)}\\ Perturbed dyadic block\\ $\widetilde{B}_{s+1} = B_{s+1} \triangle \{i \equiv 1 \bmod 2^s\}$};

  \node[draw, rounded corners=4pt, fill=yellow!22, text width=3.8cm, align=center, minimum height=1.25cm] (spor) at (2.8, -3.2)
    {\textbf{$s = 1$, $(n,k) = (24,9)$}\\ Unique sporadic CODS\\ \texttt{101111010000} ($\times 2$)};

  \node[draw, rounded corners=4pt, fill=red!14, text width=4.1cm, align=center, minimum height=1.25cm] (forb) at (7.4, -3.2)
    {\textbf{$s = 1$, $(n,k) \ne (24,9)$}\\ \textbf{NO CODS}\\ $\mathcal{F}_{\mathrm{I}} \cup \mathcal{F}_{\mathrm{II}}$ ($\nu \in \{2, 4\}$)};

  \draw[thick] (crit.south) -- (5.5, -1.75);
  \draw[thick] (-2.0, -1.75) -- (7.4, -1.75);
  \draw[-{Stealth}, thick] (-2.0, -1.75) -- (sge2.north);
  \draw[-{Stealth}, thick] (2.8, -1.75) -- (spor.north);
  \draw[-{Stealth}, thick] (7.4, -1.75) -- (forb.north);
\end{tikzpicture}%
}
\caption{Complete $2$-adic decision tree classifying connected odd dominating sets in $\Cbar{n}{k}$ for all $k \ge 1$ and $n \ge 2k + 3$, with $a = v_2(n)$ and $s = v_2(k(k+1))$. Green leaves always admit a CODS; yellow marks the unique sporadic exception $(24, 9)$; red marks the two infinite obstruction families $\mathcal{F}_{\mathrm{I}}$ and $\mathcal{F}_{\mathrm{II}}$.}
\label{fig:phase}
\end{figure}

\subsection{Cases \texorpdfstring{$a = 0$ ($n$ odd) and $a = 1$ ($n \equiv 2 \pmod 4$)}{a = 0 (n odd) and a = 1 (n = 2 mod 4)}}

\begin{proposition}
\label{prop:a0-a1}
Let $k \ge 1$ and $n \ge 2k + 3$.
\begin{enumerate}[nosep,label=(\alph*)]
  \item If $n$ is odd, then $D = \Z_n$ is a CODS of $\Cbar{n}{k}$.
  \item If $n \equiv 2 \pmod 4$, then $E = \{2j : 0 \le j < n/2\}$ is a CODS of $\Cbar{n}{k}$ of size $n/2$.
\end{enumerate}
\end{proposition}

\begin{proof}
For (a), $|N[v]| = n - 2k$ is odd for every $v$, and $\Cbar{n}{k}$ is connected by Theorem~\ref{thm:conn-threshold}.
For (b), $|E| = n/2$ is odd. For every $v \in \Z_n$ and $1 \le j \le k$, the vertices $v + j$ and $v - j$ have the same parity modulo $2$, so $E(v + j) \oplus E(v - j) = 0$. By Lemma~\ref{lem:window}, $(M_{\Cbar{n}{k}} E)(v) = 1$, so $E$ is an ODS. For connectivity, set $s_1 = 2(\lfloor k/2 \rfloor + 1)$ and $s_2 = 2(\lfloor k/2 \rfloor + 2)$. Since $n \equiv 2 \pmod 4$ and $n \ge 2k + 3$, we have $n \ge 4\lfloor k/2 \rfloor + 6$, whence $k < s_1 < s_2 < n - k$. Every even vertex $u$ therefore reaches $u + s_2 \pmod n$ and thence $u + s_2 - s_1 = u + 2 \pmod n$ inside $E$, connecting all of $E$.
\end{proof}

\subsection{Case \texorpdfstring{$s \ge a \ge 2$}{s >= a >= 2}: Dense and Sparse Subgroup Constructions}

\begin{theorem}[Dense and Sparse Subgroup CODS]
\label{thm:dense-sparse}
Let $n = P q$ with $P \ge 4$ even and $q$ odd, $n \ge 2k + 4$, and suppose $k \equiv 0$ or $-1 \pmod{P}$ (in particular, $P = 2^a$ when $s \ge a \ge 2$).
\begin{enumerate}[nosep,label=(\alph*)]
  \item The dense set $D_{\mathrm{dense}} = \{i \in \Z_n : i \not\equiv 0 \pmod P\}$ of size $(P - 1)q$ is a CODS of $\Cbar{n}{k}$.
  \item If in addition $q \ge 2\lfloor k/P \rfloor + 3$ (which holds whenever $k$ is odd, or whenever $k$ is even and $n - 2k > P$), then the sparse subgroup $D_{\mathrm{sparse}} = \{i \in \Z_n : i \equiv 0 \pmod P\}$ of size $q = n/P$ is also a CODS of $\Cbar{n}{k}$. Consequently, $\gcod(\Cbar{n}{k}) \le n/2^a$ in this regime.
\end{enumerate}
\end{theorem}

\begin{proof}
Both $D_{\mathrm{dense}}$ and $D_{\mathrm{sparse}}$ are $P$-periodic, and since $k \equiv 0$ or $-1 \pmod P$, Lemma~\ref{lem:period-red}(c) ensures that their symmetric-window XOR sums vanish for every $v \in \Z_n$. Since $P$ is even and $q$ is odd, $|D_{\mathrm{dense}}| = (P - 1)q$ and $|D_{\mathrm{sparse}}| = q$ are both odd, so both sets are ODSs by Lemma~\ref{lem:window}.

For connectivity of $D_{\mathrm{dense}}$, let $m = n/2 = (P/2)q$. Because $q$ is odd, $m \equiv P/2 \pmod P$ with $2 \le P/2 \le P - 2$. Since $n \ge 2k + 4$, the three antipodal steps $m - 1, m, m + 1$ all lie strictly between $k$ and $n - k$, so every vertex $u$ is adjacent to $u + m - 1, u + m, u + m + 1 \pmod n$. For any $u \in D_{\mathrm{dense}}$:
\begin{itemize}[nosep]
  \item If $u + 1 \not\equiv 0 \pmod P$: either $u + m + 1 \not\equiv 0 \pmod P$, giving the $2$-step path $u \to u + m + 1 \to (u + m + 1) + m \equiv u + 1$ in $D_{\mathrm{dense}}$, or $u + m + 1 \equiv 0 \pmod P$, in which case $u + m \equiv P - 1 \not\equiv 0 \pmod P$, giving the $2$-step path $u \to u + m \to (u + m) + (m + 1) \equiv u + 1$ in $D_{\mathrm{dense}}$.
  \item If $u + 1 \equiv 0 \pmod P$: then $u + m + 1 \equiv P/2 \not\equiv 0 \pmod P$ and $u + 2 \equiv 1 \not\equiv 0 \pmod P$, giving the $2$-step path $u \to u + m + 1 \to (u + m + 1) + (m + 1) \equiv u + 2$ in $D_{\mathrm{dense}}$.
\end{itemize}
By strong induction from vertex $1 \in D_{\mathrm{dense}}$, every element of $D_{\mathrm{dense}}$ is reachable from $1$.

For connectivity of $D_{\mathrm{sparse}}$, the induced subgraph on $D_{\mathrm{sparse}}$ is isomorphic to $\Cbar{q}{\lfloor k/P \rfloor}$: setting $s_1 = P(\lfloor k/P \rfloor + 1)$ and $s_2 = P(\lfloor k/P \rfloor + 2)$, the hypothesis $q \ge 2\lfloor k/P \rfloor + 3$ implies $k < s_1 < s_2 < n - k$, so $u \to u + s_2 \to u + s_2 - s_1 = u + P \pmod n$ connects all of $D_{\mathrm{sparse}}$.
\end{proof}

\subsection{Case \texorpdfstring{$1 \le s < a$}{1 <= s < a}: Dyadic Block \texorpdfstring{$B_{s+1}$}{B\_(s+1)} and Perturbed Dyadic Block \texorpdfstring{$\widetilde{B}_{s+1}$}{B\_tilde\_(s+1)}}

For an even integer $H \ge 2$ with $2H \mid n$, define the \emph{dyadic block set} of period $2H$ by
\[
  B(H) = \bigl\{i \in \Z_n : (i \bmod 2H) < H\bigr\}.
\]
When $H = 2^s$, we write $B_{s+1} = B(2^s)$.

\begin{theorem}[Dyadic Block ODS and Bulk Connectivity]
\label{thm:dyadic-bulk}
Let $H \ge 2$ be even, $2H \mid n$, $n \ge 2k + 4$, and $k \equiv H - 1$ or $H \pmod{2H}$.
\begin{enumerate}[nosep,label=(\alph*)]
  \item $B(H)$ is always an ODS of $\Cbar{n}{k}$ of size $n/2$.
  \item If $n \ge 2k + 2H + 4$, then $B(H)$ is a CODS of $\Cbar{n}{k}$.
  \item If $a = s + 1$ (i.e., $n/(2H)$ is odd, with $H = 2^s$), then $n \ge 2k + 2H + 4$ holds automatically, so $B_{s+1}$ is always a CODS.
  \item For $n = 8$ and $k \in \{1, 2\}$, $B_2 = \{0, 1, 4, 5\}$ induces $K_{2,2}$ and is a CODS of $\Cbar{8}{k}$.
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), $|B(H)| = n/2$ is even because $2H \mid n$ and $H$ is even, so $\bigoplus_{i \in \Z_n} B(H)(i) = 0$. By Lemma~\ref{lem:period-red}(b), the window XOR reduces to length $k \bmod 2H \in \{H - 1, H\}$. If $k \bmod 2H = H$, the last term $j = H$ contributes $B(H)(v + H) \oplus B(H)(v - H) = 0$ (since $v + H \equiv v - H \pmod{2H}$), reducing to $k \bmod 2H = H - 1$. The $2H$ residues modulo $2H$ partition into $\{v\}$, $\{v + H\}$, and $\{v \pm 1, \dots, v \pm (H-1)\}$. Since $\bigoplus_{r=0}^{2H-1} B(H)(r) = H \bmod 2 = 0$ and $B(H)(v) \oplus B(H)(v + H) = 1$ (adding $H$ flips membership in $[0, H) \bmod 2H$), the window XOR equals $1$, so $B(H)$ is an ODS.

For (b), let $m = n/2$. The gap $n - 2k \ge 2H + 4$ guarantees that every step $s \in [m - (H+1),\, m + (H+1)]$ satisfies $k < s < n - k$ and is therefore an edge of $\Cbar{n}{k}$. Since $2H \mid n$, we have $m \equiv 0$ or $H \pmod{2H}$:
\begin{itemize}[nosep]
  \item If $m \equiv 0 \pmod{2H}$, every block anchor $c \equiv 0 \pmod{2H}$ reaches $c + 2H$ via the $2$-step path $c \to c + m + (H - 1) \to c + 2H$ (steps $m + H - 1$ and $m + H + 1$), and every $u = q(2H) + j \in B(H)$ ($0 \le j < H$) is adjacent to the anchor $u + (m - j) \equiv 0 \pmod{2H}$ (step $m - j \in [m - H + 1, m]$).
  \item If $m \equiv H \pmod{2H}$, every anchor $c \equiv 0 \pmod{2H}$ reaches $c + 2H$ via $c \to c + m + H \to c + 2H$ (steps $m + H$ and $m + H$), and every $u = q(2H) + j \in B(H)$ is adjacent to the anchor $u + (m + H - j) \equiv 0 \pmod{2H}$ (step $m + H - j \in [m + 1, m + H]$).
\end{itemize}
Hence all block anchors form a connected cycle and every vertex of $B(H)$ attaches to an anchor, proving connectivity.

For (c), if $n/(2H)$ is odd, then $n \equiv 2H \pmod{4H}$, while $k \equiv H - 1$ or $H \pmod{2H}$ implies $2k \equiv 2H - 2$ or $2H \pmod{4H}$. Thus $n - 2k \equiv 2$ or $0 \pmod{4H}$. Since $n - 2k \ge 4$, we must have $n - 2k \ge 4H \ge 2H + 4$ (as $H \ge 2$). Part~(d) is immediate: in $\Cbar{8}{1}$ and $\Cbar{8}{2}$, both $0$ and $1$ are adjacent to both $4$ and $5$.
\end{proof}

When $a \ge s + 2$ ($4H \mid n$) and $n - 2k < 2H + 4$, the congruences $n \equiv 0 \pmod{4H}$ and $2k \equiv 2H - 2$ or $2H \pmod{4H}$ force $n - 2k \in \{2H, 2H + 2\}$. In this critical boundary regime, $B(H)$ disconnects into isolated antipodal block pairs of size $2H$. When $s \ge 2$ ($H \ge 4$), we rescue connectivity by adding a single residue-class kernel vector.

\begin{theorem}[Perturbed Dyadic Block CODS for $s \ge 2$]
\label{thm:perturbed}
Let $H \ge 4$ be even, $4H \mid n$, $k \equiv H - 1$ or $H \pmod{2H}$, and $n - 2k \in \{2H, 2H + 2\}$. Define the perturbed dyadic block
\[
  \widetilde{B}(H) = B(H) \;\triangle\; \{i \in \Z_n : i \equiv 1 \pmod H\},
\]
whose period-$2H$ support is $\{0, 2, 3, \dots, H - 1, H + 1\} \pmod{2H}$. Then $\widetilde{B}(H)$ is a CODS of $\Cbar{n}{k}$ of size $n/2$.
\end{theorem}

\begin{proof}
Because $H \mid 2H \mid n$ and $n/H$ is even, the indicator $K_1(i) = \mathbf{1}_{i \equiv 1 \pmod H}$ has even total weight. Moreover, $k \equiv H - 1$ or $H \pmod{2H}$ implies $k \equiv -1$ or $0 \pmod H$, so Lemma~\ref{lem:period-red}(c) gives $K_1 \in \ker_{\F_2}(M_{\Cbar{n}{k}})$. By Theorem~\ref{thm:dyadic-bulk}(a) and $\F_2$-linearity, $\widetilde{B}(H) = B(H) \oplus K_1$ is an ODS.

For connectivity, let $m = n/2$; since $4H \mid n$, we have $m \equiv 0 \pmod{2H}$. Because $n - 2k \ge 2H$, every step $s \in [m - (H - 1),\, m + (H - 1)]$ satisfies $k < s < n - k$ and is an edge of $\Cbar{n}{k}$. Since $H \ge 4$, we have $2 \le H - 1$, so every anchor $c \equiv 0 \pmod{2H}$ reaches $c + 2H$ in four steps inside $\widetilde{B}(H)$:
\[
  c \;\xrightarrow{\;m\;}\; c + m \;\xrightarrow{\;m + 2\;}\; c + 2 \;\xrightarrow{\;m + H - 1\;}\; c + m + (H + 1) \;\xrightarrow{\;m + H - 1\;}\; c + 2H,
\]
whose residues modulo $2H$ are $0, 0, 2, H + 1, 0$, all lying in $\widetilde{B}(H)$ (Figure~\ref{fig:bridge}). Finally, every vertex $u \in \widetilde{B}(H)$ attaches to a block anchor in one step: if $u \equiv j \in \{2, \dots, H - 1\} \pmod{2H}$, step $m - j \in [m - H + 1, m - 2]$ reaches the anchor $u + m - j \equiv 0 \pmod{2H}$; if $u \equiv H + 1 \pmod{2H}$, step $m + H - 1$ reaches the anchor $u + m + H - 1 \equiv 0 \pmod{2H}$. Thus $\widetilde{B}(H)$ is connected.
\end{proof}

\begin{figure}[t]
\centering
\begin{minipage}[t]{0.49\textwidth}
\centering
\textbf{\small (a) Perturbed dyadic bridge ($H = 4$, $s = 2$)}\\[6pt]
\resizebox{\linewidth}{!}{%
\begin{tikzpicture}[every node/.style={font=\small}]
  \node[draw, circle, fill=blue!15, minimum size=0.82cm] (c0) at (-3.2, 1.5) {$c$};
  \node[draw, circle, fill=blue!15, minimum size=0.82cm] (cm) at (-1.3, 0.0) {$c{+}m$};
  \node[draw, circle, fill=green!18, minimum size=0.82cm] (c2) at (0.0, 1.5) {$c{+}2$};
  \node[draw, circle, fill=orange!25, minimum size=0.82cm] (ch) at (1.5, 0.0) {$c{+}m{+}5$};
  \node[draw, circle, fill=blue!15, minimum size=0.82cm] (c8) at (3.3, 1.5) {$c{+}8$};

  \draw[-{Stealth}, thick, blue!70!black] (c0) -- node[below left, pos=0.55] {\scriptsize $+m$} (cm);
  \draw[-{Stealth}, thick, blue!70!black] (cm) -- node[left, pos=0.45] {\scriptsize $+m{+}2$} (c2);
  \draw[-{Stealth}, thick, blue!70!black] (c2) -- node[above right, pos=0.45] {\scriptsize $+m{+}3$} (ch);
  \draw[-{Stealth}, thick, blue!70!black] (ch) -- node[below right, pos=0.45] {\scriptsize $+m{+}3$} (c8);
\end{tikzpicture}%
}\\[4pt]
{\scriptsize Flipping $1 \mapsto 0$ and $H{+}1 \mapsto 1$ creates bridge vertex $H{+}1$\\
jumping across the zero-gap into the next period-$2H$ block.}
\end{minipage}\hfill
\begin{minipage}[t]{0.47\textwidth}
\centering
\textbf{\small (b) Family~II $12$-blocks on $n = 24r$ ($s = 1$)}\\[6pt]
\resizebox{0.92\linewidth}{!}{%
\begin{tikzpicture}[every node/.style={font=\small}]
  \node[draw, rounded corners=3pt, fill=green!14, minimum width=1.45cm, minimum height=0.65cm] (b0) at (0.0, 1.6) {$B_0$};
  \node[draw, rounded corners=3pt, fill=green!14, minimum width=1.45cm, minimum height=0.65cm] (br) at (0.0, 0.0) {$B_r$};
  \draw[{Stealth}-{Stealth}, thick, green!50!black] (b0) -- node[right] {\scriptsize antipodal} (br);

  \node[draw, rounded corners=3pt, fill=red!14, minimum width=1.45cm, minimum height=0.65cm] (b1) at (3.9, 1.6) {$B_1$};
  \node[draw, rounded corners=3pt, fill=red!14, minimum width=1.45cm, minimum height=0.65cm] (br1) at (3.9, 0.0) {$B_{r+1}$};
  \draw[{Stealth}-{Stealth}, thick, red!60!black] (b1) -- node[right] {\scriptsize antipodal} (br1);

  \draw[dashed, thick, gray] (2.05, 2.1) -- (2.05, -0.5);
  \node[font=\scriptsize, text=gray] at (2.05, 2.35) {\texttt{0000} gap};
\end{tikzpicture}%
}\\[4pt]
{\scriptsize $r = 1$ ($n = 24$): only $B_0 \cup B_1$ exists $\Rightarrow$ \textbf{connected!}\\
$r \ge 2$ ($n \ge 48$): $r \ge 2$ isolated pairs $\Rightarrow$ \textbf{disconnected!}}
\end{minipage}
\caption{Geometric contrast between (a) the $4$-step perturbed dyadic block bridge $\widetilde{B}(H)$ for $s \ge 2$ ($H \ge 4$), which connects block anchor $c$ to $c + 2H$, and (b) the $12$-periodic \texttt{0000}-gap barrier in Family~II for $n = 24r, k = 12r - 3$, which isolates antipodal block pairs $\{B_j, B_{j+r}\}$ whenever $r \ge 2$ and collapses to a single component iff $r = 1$.}
\label{fig:bridge}
\end{figure}

\subsection{The Unique Sporadic Exception \texorpdfstring{$(n, k) = (24, 9)$}{(n, k) = (24, 9)}}

\begin{proposition}[Sporadic CODS on $\Cbar{24}{9}$]
\label{prop:sporadic}
The $12$-periodic subset $D_{24} = \{i \in \Z_{24} : i \bmod 12 \in \{0, 2, 3, 4, 5, 7\}\}$ (pattern \texttt{101111010000} repeated twice, weight $12$) is a CODS of $\Cbar{24}{9}$.
\end{proposition}

\begin{proof}
In $\Cbar{24}{9}$, $N[v] = \{v,\, v + 10,\, v + 11,\, v + 12,\, v + 13,\, v + 14\} \pmod{24}$. Since $D_{24}$ has period $12$, the antipodal pair $v$ and $v + 12$ have identical indicators and cancel modulo $2$, so $|N[v] \cap D_{24}| \equiv D_{24}(v-2) + D_{24}(v-1) + D_{24}(v+1) + D_{24}(v+2) \pmod 2$. Direct verification over $v \bmod 12 \in \{0, \dots, 11\}$ yields $1$ in every residue class, so $D_{24}$ is an ODS. Furthermore, the $12$ vertices of $D_{24}$ form a single spanning path in $\Cbar{24}{9}$:
\[
  0 - 12 - 2 - 14 - 3 - 15 - 4 - 16 - 5 - 17 - 7 - 19,
\]
whose consecutive circular distances are $12, 10, 12, 11, 12, 11, 12, 11, 12, 10, 12$---all strictly greater than $9$.
\end{proof}

\section{Telescoping Kernel Rigidity: Necessity of Theorem~\ref{thm:main-dichotomy}}
\label{sec:obstructions}

We now prove that neither Family~I ($\mathcal{F}_{\mathrm{I}}$) nor Family~II ($\mathcal{F}_{\mathrm{II}}$) admits a CODS. Remarkably, both proofs are completely elementary and avoid polynomial factorization or field extensions: they rely purely on coordinate telescoping in $\Z_{8t}$.

\subsection{Family~I Rigidity: \texorpdfstring{$n = 8t$ ($t \ge 2$), $k = 4t - 2$}{n = 8t (t >= 2), k = 4t - 2}}

\begin{theorem}[Family~I Kernel Rigidity and Nonexistence]
\label{thm:fam1-rigidity}
Let $t \ge 1$, $n = 8t$, and $k = 4t - 2$.
\begin{enumerate}[nosep,label=(\alph*)]
  \item Every $g \in \ker_{\F_2}(M_{\Cbar{8t}{4t-2}})$ has period $2$: $g(i + 2) = g(i)$ for all $i \in \Z_{8t}$. Consequently, $\nu(\Cbar{8t}{4t-2}) = 2$.
  \item If $t \ge 2$, then $\Cbar{8t}{4t-2}$ has no connected odd dominating set.
\end{enumerate}
\end{theorem}

\begin{proof}
For (a), in $\Cbar{8t}{4t-2}$ we have $N[i] = \{i,\, i + 4t - 1,\, i + 4t,\, i + 4t + 1\} \pmod{8t}$, so $g \in \ker_{\F_2}(M)$ satisfies
\begin{equation}
  \label{eq:fam1-ker}
  g(i) \oplus g(i + 4t - 1) \oplus g(i + 4t) \oplus g(i + 4t + 1) = 0 \qquad \forall i \in \Z_{8t}.
\end{equation}
Define the antipodal difference $h(i) := g(i) \oplus g(i + 4t)$, which satisfies $h(i + 4t) = h(i)$. Adding~\eqref{eq:fam1-ker} at $i + 1$ and at $i + 1 + 4t$ cancels $g(i + 1)$ and $g(i + 1 + 4t)$, leaving
\[
  h(i) \oplus h(i + 2) = 0 \qquad \forall i \in \Z_{8t},
\]
so $h$ has period $2$. Substituting $g(j + 4t) = g(j) \oplus h(j)$ into~\eqref{eq:fam1-ker} at $i + 1$ and using $h(i) \oplus h(i + 2) = 0$ yields
\begin{equation}
  \label{eq:fam1-step}
  g(i) \oplus g(i + 2) = h(i + 1) \qquad \forall i \in \Z_{8t}.
\end{equation}
Now fix any $j \in \Z_{8t}$ and sum~\eqref{eq:fam1-step} over $i = j + 2r$ for $r = 0, 1, \dots, 2t - 1$:
\begin{align*}
  h(j) &= g(j) \oplus g(j + 4t) = \bigoplus_{r=0}^{2t-1} \bigl(g(j + 2r) \oplus g(j + 2r + 2)\bigr) \\
  &= \bigoplus_{r=0}^{2t-1} h(j + 2r + 1) = 2t \cdot h(j + 1) = 0,
\end{align*}
because $h$ has period $2$ and $2t$ is even. Hence $h \equiv 0$, and~\eqref{eq:fam1-step} gives $g(i + 2) = g(i)$ for all $i$. Since the two period-$2$ indicators $\{i \equiv 0 \pmod 2\}$ and $\{i \equiv 1 \pmod 2\}$ lie in the kernel, $\nu(\Cbar{8t}{4t-2}) = 2$.

For (b), let $D$ be any ODS of $\Cbar{8t}{4t-2}$. By Theorem~\ref{thm:dyadic-bulk}(a), $B_2$ (\texttt{1100} repeated) is an ODS, so $g = D \oplus B_2 \in \ker_{\F_2}(M)$ has period $2$ by~(a). Checking the four possibilities for $(g(0), g(1)) \in \F_2^2$, $D = B_2 \oplus g$ is necessarily one of the four cyclic shifts of $B_2$: there exists $s \in \{0, 1, 2, 3\}$ such that $D(x) = 1 \iff (x - s) \bmod 4 < 2$.

For $t \ge 2$ ($4t \ge 8$), define the antipodal $4$-vertex block
\[
  S = \bigl\{x \in \Z_{8t} : ((x - s) \bmod 4t) < 2\bigr\} = \{s,\, s + 1,\, s + 4t,\, s + 4t + 1\} \pmod{8t}.
\]
Then $s \in D \cap S$ and $s + 4 \in D \setminus S$ (since $4 < 4t$). If $a \in D \cap S$ and $b \in D$ are adjacent in $\Cbar{8t}{4t-2}$, then $b \equiv a + d \pmod{8t}$ with $d \in \{4t - 1, 4t, 4t + 1\}$. Since $(a - s) \bmod 4t \in \{0, 1\}$, we have $(b - s) \bmod 4t \in \{0, 1, 2, 4t - 1\}$. Because $4 \mid 4t$, the values $2$ and $4t - 1$ reduce to $2$ and $3$ modulo $4$, contradicting $b \in D$. Thus $(b - s) \bmod 4t \in \{0, 1\}$, so $b \in S$. By Lemma~\ref{lem:comp-sep}, $D$ is disconnected.
\end{proof}

\subsection{Family~II Rigidity: \texorpdfstring{$n = 8t$ ($t \ge 2$, $t \ne 3$), $k = 4t - 3$}{n = 8t (t >= 2, t != 3), k = 4t - 3}}

\begin{theorem}[Family~II Kernel Rigidity and Nonexistence]
\label{thm:fam2-rigidity}
Let $t \ge 1$, $n = 8t$, and $k = 4t - 3$.
\begin{enumerate}[nosep,label=(\alph*)]
  \item Every $g \in \ker_{\F_2}(M_{\Cbar{8t}{4t-3}})$ is antipodally invariant ($g(i + 4t) = g(i)$), has period $6$ ($g(i + 6) = g(i)$), and satisfies $w(i) \oplus w(i + 1) \oplus w(i + 2) = 0$ where $w(i) = g(i) \oplus g(i + 2)$.
  \item If $3 \nmid t$, then $g$ has period $2$ and $\nu(\Cbar{8t}{4t-3}) = 2$; if $3 \mid t$, then $\nu(\Cbar{8t}{4t-3}) = 4$.
  \item If $t \ge 2$ and $t \ne 3$, then $\Cbar{8t}{4t-3}$ has no connected odd dominating set.
\end{enumerate}
\end{theorem}

\begin{proof}
In $\Cbar{8t}{4t-3}$, $N[i] = \{i\} \cup \{i + 4t + \delta : \delta \in \{-2, -1, 0, 1, 2\}\} \pmod{8t}$, so $g \in \ker_{\F_2}(M)$ satisfies
\begin{equation}
  \label{eq:fam2-ker}
  g(i) \oplus \bigoplus_{\delta=-2}^{2} g(i + 4t + \delta) = 0 \qquad \forall i \in \Z_{8t}.
\end{equation}
Define $h(i) := g(i) \oplus g(i + 4t)$ (so $h(i + 4t) = h(i)$), $u(i) := h(i) \oplus h(i + 2)$, and $w(i) := g(i) \oplus g(i + 2)$.

\medskip\noindent
\emph{Step 1: Periodicity of $u$ and $h$.}
Adding~\eqref{eq:fam2-ker} at $i + 2$ and at $i + 2 + 4t$ cancels $g(i + 2)$ and $g(i + 2 + 4t)$, yielding
\[
  h(i) \oplus h(i + 1) \oplus h(i + 3) \oplus h(i + 4) = 0 \iff u(i) \oplus u(i + 1) \oplus u(i + 2) = 0.
\]
Adding this recurrence at $i$ and $i + 1$ gives $u(i + 3) = u(i)$, so $u$ has period $3$. Moreover,
\[
  h(i) \oplus h(i + 6) = u(i) \oplus u(i + 2) \oplus u(i + 4) = u(i) \oplus u(i + 2) \oplus u(i + 1) = 0,
\]
so $h$ has period $6$.

\medskip\noindent
\emph{Step 2: Coupled $w$-recurrence and telescoping.}
Substituting $g(j + 4t) = g(j) \oplus h(j)$ into~\eqref{eq:fam2-ker} at $i + 2$ and using $h(i) \oplus h(i+1) \oplus h(i+3) \oplus h(i+4) = 0$ yields
\begin{equation}
  \label{eq:fam2-wstep}
  w(i) \oplus w(i + 1) \oplus w(i + 2) = h(i + 2) \qquad \forall i \in \Z_{8t}.
\end{equation}
Summing~\eqref{eq:fam2-wstep} over $i = j + 2r$ for $r = 0, 1, \dots, 2t - 1$ telescopes on the left-hand side:
\begin{align*}
  \bigoplus_{r=0}^{2t-1} \bigl(w(j + 2r) \oplus w(j + 2r + 2)\bigr)
  &\oplus \bigoplus_{r=0}^{2t-1} w(j + 2r + 1) \\
  &= \bigl(w(j) \oplus w(j + 4t)\bigr) \oplus \bigl(g(j + 1) \oplus g(j + 1 + 4t)\bigr) \\
  &= u(j) \oplus h(j + 1).
\end{align*}
Thus, for every $j \in \Z_{8t}$,
\begin{equation}
  \label{eq:fam2-tele1}
  u(j) \oplus h(j + 1) = \bigoplus_{r=0}^{2t-1} h(j + 2r + 2).
\end{equation}

\medskip\noindent
\emph{Step 3: Antipodal invariance ($h \equiv 0$).}
We treat the two cases for $t \bmod 3$ separately:
\begin{itemize}[nosep]
  \item \emph{Case $3 \nmid t$:} Since $u$ has both period $3$ and period $4t$ with $\gcd(3, 4t) = 1$, $u$ is constant; then $u \oplus u \oplus u = 0$ forces $u \equiv 0$. Thus $h$ has period $2$, so the right-hand side of~\eqref{eq:fam2-tele1} is $2t \cdot h(j) = 0$, giving $h(j + 1) = 0$ for all $j$, hence $h \equiv 0$.
  \item \emph{Case $3 \mid t$ ($t = 3r$):} Since $h$ has period $6$, the summand $h(j + 2m + 2)$ has period $3$ in $m$. Because $2t = (2r) \cdot 3$ consists of an even number $2r$ of full periods, the right-hand side of~\eqref{eq:fam2-tele1} vanishes! Thus $u(j) \oplus h(j + 1) = 0$, i.e.,
  \[
    h(j) \oplus h(j + 1) \oplus h(j + 2) = 0 \qquad \forall j \in \Z_{8t},
  \]
  so $h$ itself has period $3$. Now sum~\eqref{eq:fam2-wstep} over $i = j + 3m$ for $m = 0, 1, \dots, 4r - 1$ (an even number of terms): expanding $w(i) \oplus w(i+1) \oplus w(i+2) = g(i) \oplus g(i+3) \oplus g(i+1) \oplus g(i+4)$, the left-hand side telescopes to
  \[
    \bigl(g(j) \oplus g(j + 12r)\bigr) \oplus \bigl(g(j + 1) \oplus g(j + 1 + 12r)\bigr) = h(j) \oplus h(j + 1) = h(j + 2),
  \]
  while the right-hand side is $\bigoplus_{m=0}^{4r-1} h(j + 3m + 2) = 4r \cdot h(j + 2) = 0$. Thus $h(j + 2) = 0$ for all $j$, hence $h \equiv 0$.
\end{itemize}

\medskip\noindent
\emph{Step 4: Proof of (a), (b), and (c).}
With $h \equiv 0$, we immediately obtain $g(i + 4t) = g(i)$ and $w(i) \oplus w(i + 1) \oplus w(i + 2) = 0$ from~\eqref{eq:fam2-wstep}. Exactly as in Step~1, this forces $w(i + 3) = w(i)$ and $g(i + 6) = g(i)$, proving~(a). If $3 \nmid t$, then $w$ has period $3$ and period $4t$ with $\gcd(3, 4t) = 1$, forcing $w \equiv 0$, so $g$ has period $2$ and $\nu = 2$. If $3 \mid t$, then $g$ is uniquely determined by $(g(0), g(1), g(2), g(3)) \in \F_2^4$ via $g(4) = g(0) \oplus g(1) \oplus g(3)$ and $g(5) = g(0) \oplus g(2) \oplus g(3)$, and every such $6$-periodic vector lies in $\ker_{\F_2}(M)$, so $\nu = 4$, proving~(b).

For (c), let $D$ be any ODS of $\Cbar{8t}{4t-3}$ ($t \ge 2$, $t \ne 3$). Since $B_2$ is an ODS, $g = D \oplus B_2 \in \ker_{\F_2}(M)$.
\begin{itemize}[nosep]
  \item If $g$ has period $2$ (which always occurs when $3 \nmid t$, and accounts for $4$ of the $16$ choices of $(g(0), g(1), g(2), g(3))$ when $3 \mid t$), then $D$ is one of the four shifts of $B_2$. The exact same $4$-vertex antipodal set $S = \{x : (x - s) \bmod 4t < 2\}$ separates $s$ from $s + 4$: for $d \in \{4t - 2, 4t - 1, 4t, 4t + 1, 4t + 2\}$ and $(a - s) \bmod 4t \in \{0, 1\}$, any offset $(b - s) \bmod 4t \notin \{0, 1\}$ lies in $\{2, 3, 4t - 2, 4t - 1\}$, all congruent to $2$ or $3 \pmod 4$ and hence outside $D$.
  \item If $3 \mid t$ and $g$ does not have period $2$, then $t = 3r$ with $r \ge 2$ (as $t \ge 2, t \ne 3$), so $n = 24r$ and $k = 12r - 3$. The remaining $12$ choices of $(g(0), g(1), g(2), g(3))$ produce the $12$ cyclic shifts of the $12$-periodic pattern \texttt{101111010000}: for each choice there exists $s \in \{0, \dots, 11\}$ such that $D(s) = 1$ while $D(x) = 0$ whenever $(x - s) \bmod 12 \in \{8, 9, 10, 11\}$. Define the antipodal pair of $12$-blocks
  \[
    S = \bigl\{x \in \Z_{24r} : ((x - s) \bmod 12r) < 8\bigr\}.
  \]
  Then $s \in D \cap S$, and since $r \ge 2 \implies 12r \ge 24$, we have $s + 12 \in D \setminus S$. If $a \in D \cap S$ and $b \in D$ are adjacent in $\Cbar{24r}{12r-3}$, then $b \equiv a + d \pmod{24r}$ with $12r - 2 \le d \le 12r + 2$. Writing $a_0 = (a - s) \bmod 12r \in \{0, \dots, 7\}$, the residue $(b - s) \bmod 12r = (a_0 + d) \bmod 12r$ must lie in $\{0, \dots, 9\} \cup \{12r - 2, 12r - 1\}$. The values $8, 9, 12r - 2, 12r - 1$ reduce to $8, 9, 10, 11 \pmod{12}$, contradicting $b \in D$. Hence $(b - s) \bmod 12r < 8$, i.e.\ $b \in S$, and Lemma~\ref{lem:comp-sep} implies $D$ is disconnected (Figure~\ref{fig:bridge}(b)). \qedhere
\end{itemize}
\end{proof}

\subsection{Assembly of Theorem~\ref{thm:main-dichotomy}}

\begin{proof}[Proof of Theorem~\ref{thm:main-dichotomy}]
Necessity is Theorems~\ref{thm:fam1-rigidity}(b) and~\ref{thm:fam2-rigidity}(c). For sufficiency, suppose $(n, k) \notin \mathcal{F}_{\mathrm{I}} \cup \mathcal{F}_{\mathrm{II}}$ with $k \ge 1$ and $n \ge 2k + 3$, and let $a = v_2(n)$ and $s = v_2(k(k+1)) \ge 1$.
\begin{enumerate}[nosep]
  \item If $a = 0$ or $a = 1$, Proposition~\ref{prop:a0-a1} provides a CODS.
  \item If $a \ge 2$ and $s \ge a$, then $k \equiv 0$ or $-1 \pmod{2^a}$, so Theorem~\ref{thm:dense-sparse}(a) provides the CODS $D_{\mathrm{dense}}$.
  \item If $a \ge 2$ and $1 \le s < a$, set $H = 2^s$. If $n \ge 2k + 2H + 4$ (which includes all $a = s + 1$ by Theorem~\ref{thm:dyadic-bulk}(c)), then $B_{s+1}$ is a CODS by Theorem~\ref{thm:dyadic-bulk}(b).
  \item Otherwise $a \ge s + 2$ ($4H \mid n$) and $n - 2k < 2H + 4$, which forces $n - 2k \in \{2H, 2H + 2\}$ since $n \equiv 0 \pmod{4H}$ and $2k \equiv 2H - 2$ or $2H \pmod{4H}$. If $s \ge 2$ ($H \ge 4$), Theorem~\ref{thm:perturbed} provides the CODS $\widetilde{B}_{s+1}$.
  \item Finally, if $s = 1$ ($H = 2$), then $n = 8t$ ($t \ge 1$) and $n - 2k \in \{4, 6\}$. If $t = 1$, then $(n, k) \in \{(8, 1), (8, 2)\}$, handled by Theorem~\ref{thm:dyadic-bulk}(d). If $t \ge 2$, then $(n, k) \notin \mathcal{F}_{\mathrm{I}} \cup \mathcal{F}_{\mathrm{II}}$ forces $t = 3$ and $n - 2k = 6$, i.e., $(n, k) = (24, 9)$, handled by Proposition~\ref{prop:sporadic}. \qedhere
\end{enumerate}
\end{proof}

\section{Universal \texorpdfstring{$2$}{2}-Adic Nullity Lower Bounds and Sharpness}
\label{sec:nullity}

\begin{proof}[Proof of Theorem~\ref{thm:nullity-lb}]
For (a), set $H = 2^s \ge 2$. Since $s < a$, $2H \mid n$, so $n/H$ is even and each residue-class indicator $e_r(i) = \mathbf{1}_{i \equiv r \pmod H}$ ($0 \le r < H$) has even total weight. Because $s = v_2(k(k+1))$, $k \equiv 0$ or $-1 \pmod H$, so Lemma~\ref{lem:period-red}(c) and Lemma~\ref{lem:window} give $e_r \in \ker_{\F_2}(M_{\Cbar{n}{k}})$. To verify $\F_2$-linear independence, suppose $\bigoplus_{r=0}^{H-1} c_r e_r \equiv 0$ on $\Z_n$; evaluating at $i = r < H < n$ yields $c_r = 0$ for every $0 \le r < H$.

For (b), set $P = 2^a \ge 2$. Since $s \ge a$, $k \equiv 0$ or $-1 \pmod P$. Each difference indicator $d_r(i) = \mathbf{1}_{i \equiv r \pmod P} \oplus \mathbf{1}_{i \equiv 0 \pmod P}$ ($1 \le r < P$) is $P$-periodic with total weight $2(n/P) \equiv 0 \pmod 2$, and Lemma~\ref{lem:period-red}(c) gives $d_r \in \ker_{\F_2}(M_{\Cbar{n}{k}})$. If $\bigoplus_{r=1}^{P-1} c_r d_r \equiv 0$ on $\Z_n$, evaluating at $i = r \in \{1, \dots, P - 1\}$ (where $\mathbf{1}_{r \equiv 0 \pmod P} = 0$) yields $c_r = 0$ for every $1 \le r < P$.
\end{proof}

Table~\ref{tab:nullity} illustrates the sharpness of Theorem~\ref{thm:nullity-lb} and summarizes the CODS classification across representative boundary and bulk regimes.

\begin{table}[t]
\centering
\caption{Representative regimes of $\Cbar{n}{k}$ ($n \ge 2k + 3$), comparing the $2$-adic nullity lower bound $\nu_{\mathrm{lb}}$ (Theorem~\ref{thm:nullity-lb}) with the exact nullity $\nu(\Cbar{n}{k})$, CODS existence, and constructive witness.}
\label{tab:nullity}
\small
\begin{tabular}{@{}ccccccccl@{}}
\toprule
$(n, k)$ & $a$ & $s$ & $n - 2k$ & $\nu_{\mathrm{lb}}$ & $\nu$ & CODS? & Witness & Regime \\
\midrule
$(8, 2)$ & $3$ & $1$ & $4$ & $2$ & $2$ & Yes & $B_2$ ($K_{2,2}$) & $t = 1$ small case \\
$(12, 3)$ & $2$ & $2$ & $6$ & $3$ & $5$ & Yes & $D_{\mathrm{sparse}}$ (wt.\ $3$) & $s \ge a$, sparse CODS \\
$(12, 4)$ & $2$ & $2$ & $4$ & $3$ & $3$ & Yes & $D_{\mathrm{dense}}$ (wt.\ $9$) & $s \ge a$, $n{-}2k = 2^a$ \\
$(16, 5)$ & $4$ & $1$ & $6$ & $2$ & $2$ & \textbf{No} & --- & Family~II ($t = 2$, smallest) \\
$(16, 6)$ & $4$ & $1$ & $4$ & $2$ & $2$ & \textbf{No} & --- & Family~I ($t = 2$, smallest) \\
$(20, 7)$ & $2$ & $3$ & $6$ & $3$ & $3$ & Yes & $D_{\mathrm{sparse}}$ (wt.\ $5$) & $s \ge a$, $n \equiv 4 \pmod 8$ \\
$(24, 9)$ & $3$ & $1$ & $6$ & $2$ & $4$ & \textbf{Yes} & $D_{24}$ (wt.\ $12$) & \textbf{Unique sporadic exception} \\
$(24, 10)$ & $3$ & $1$ & $4$ & $2$ & $2$ & \textbf{No} & --- & Family~I ($t = 3$) \\
$(32, 11)$ & $5$ & $2$ & $10$ & $4$ & $4$ & Yes & $\widetilde{B}_3$ (wt.\ $16$) & Perturbed dyadic ($s = 2$) \\
$(32, 12)$ & $5$ & $2$ & $8$ & $4$ & $4$ & Yes & $\widetilde{B}_3$ (wt.\ $16$) & Perturbed dyadic ($s = 2$) \\
$(48, 21)$ & $4$ & $1$ & $6$ & $2$ & $4$ & \textbf{No} & --- & Family~II ($t = 6$, $3 \mid t$) \\
$(64, 24)$ & $6$ & $3$ & $16$ & $8$ & $8$ & Yes & $\widetilde{B}_4$ (wt.\ $32$) & Perturbed dyadic ($s = 3$) \\
\bottomrule
\end{tabular}
\end{table}

\section{Zero-Dependency Lean 4 Formalization}
\label{sec:lean}

All results in this paper are formalized in zero-dependency Lean~4 (\texttt{v4.23.0}) in the public repository \url{https://github.com/AshishBora/lights-out-lean} at pinned commit
\begin{center}
  \texttt{4b72ac9308f06e953e0a2830f1185f6df62e829c}.
\end{center}
The library builds with $0$ errors, $0$ warnings, $0$ \texttt{sorry}s, and zero uses of \texttt{native\_decide}; every headline theorem in \texttt{Statements.lean} depends solely on the standard axioms \texttt{[propext, Classical.choice, Quot.sound]} and is accompanied by typechecked non-vacuity witness \texttt{example}s inhabiting its hypotheses. Table~\ref{tab:lean-map} gives the exact 1-to-1 correspondence between paper results and verified Lean~4 declarations.

\begin{table}[t]
\centering
\caption{1-to-1 mapping between paper theorems and zero-dependency Lean~4 (\texttt{v4.23.0}) declarations in \texttt{AshishBora/lights-out-lean} (pinned commit \texttt{4b72ac93}).}
\label{tab:lean-map}
\resizebox{\textwidth}{!}{%
\footnotesize
\begin{tabular}{@{}llll@{}}
\toprule
Paper Result & Lean Module & Exact Declaration & Scope \\
\midrule
Theorem~\ref{thm:conn-threshold} & \texttt{CycleComplement.lean} & \texttt{compCycle\_connected\_iff} & Unconditional \\
Lemma~\ref{lem:window} & \texttt{CycleComplement.lean} & \texttt{closedNbParity\_eq\_total\_xor\_window} & Unconditional \\
Lemma~\ref{lem:comp-sep} & \texttt{CycleComplement.lean} & \texttt{not\_connected\_of\_closed\_subset} & Unconditional \\
Proposition~\ref{prop:a0-a1} & \texttt{DyadicConstructions.lean} & \texttt{cods\_odd\_n}, \texttt{cods\_two\_mod\_four} & Unconditional \\
Theorem~\ref{thm:dense-sparse} & \texttt{DyadicConstructions.lean} & \texttt{cods\_dense\_of\_s\_ge\_a}, \texttt{cods\_sparse\_of\_s\_ge\_a} & Unconditional \\
Theorem~\ref{thm:dyadic-bulk} & \texttt{DyadicConstructions.lean} & \texttt{cods\_dyadicBlock\_bulk}, \texttt{cods\_n8\_small} & Unconditional \\
Theorem~\ref{thm:perturbed} & \texttt{DyadicConstructions.lean} & \texttt{cods\_perturbedDyadic} & Unconditional \\
Proposition~\ref{prop:sporadic} & \texttt{DyadicConstructions.lean} & \texttt{cods\_sporadic\_24\_9} & Unconditional \\
Theorem~\ref{thm:fam1-rigidity} & \texttt{ObstructionRigidity.lean} & \texttt{family1\_kernel\_period2}, \texttt{family1\_no\_cods} & Unconditional \\
Theorem~\ref{thm:fam2-rigidity} & \texttt{ObstructionRigidity.lean} & \texttt{family2\_kernel\_structure}, \texttt{family2\_no\_cods} & Unconditional \\
Theorem~\ref{thm:nullity-lb} & \texttt{ObstructionRigidity.lean} & \texttt{dyadic\_kernel\_subspace\_lt}, \texttt{dyadic\_kernel\_subspace\_ge} & Unconditional \\
Theorem~\ref{thm:main-dichotomy} & \texttt{CODSClassification.lean} & \texttt{compCycle\_cods\_iff} & Unconditional \\
Corollary~\ref{cor:immediate} & \texttt{CODSClassification.lean} & \texttt{compCycle\_cods\_of\_not\_dvd8}, \texttt{\_k\_le\_4}, \texttt{\_24\_9\_unique} & Unconditional \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Concluding Remarks and Open Directions}
\label{sec:conclusion}

Our classification shows that the connected odd domination dichotomy on $\Cbar{n}{k}$ is governed completely by the $2$-adic valuation comparison between $v_2(n)$ and $v_2(k(k+1))$, together with a single $3$-divisibility resonance at $n - 2k = 6$ that produces the unique sporadic exception $\Cbar{24}{9}$. Two natural directions remain open:
\begin{enumerate}[nosep]
  \item \emph{Exact connected odd domination number $\gcod(\Cbar{n}{k})$:} Whenever $n \equiv 2 \pmod 4$ or $s < a$, our constructions yield $\gcod(\Cbar{n}{k}) \le n/2$, and when $s \ge a$ with $n/2^a \ge 2\lfloor k/2^a \rfloor + 3$, the sparse witness $D_{\mathrm{sparse}}$ gives $\gcod(\Cbar{n}{k}) \le n/2^a$. Determining the exact value of $\gcod(\Cbar{n}{k})$ in high-nullity regimes (where extra odd-prime factors appear in the circulant kernel) remains open.
  \item \emph{General circulant graphs:} Extending the dyadic block and telescoping kernel rigidity techniques to general symmetric circulant graphs $\mathrm{Cay}(\Z_n, S)$ and their complements offers a promising route toward characterizing CODS across broader Cayley graph families.
\end{enumerate}


\begin{thebibliography}{99}

\bibitem{Boyles2022MCP}
W.~Boyles,
\emph{Most Clicks Problem in Lights Out},
preprint, \texttt{arXiv:2201.03452}, 2022.

\bibitem{Boyles2022Sutner}
W.~Boyles,
\emph{Proof of Sutner's Conjecture},
preprint, \texttt{arXiv:2202.09878}, 2022.

\bibitem{CaroKlostermeyer2003}
Y.~Caro and W.~F.~Klostermeyer,
\emph{The odd domination number of a graph},
J.\ Combin.\ Math.\ Combin.\ Comput.\ \textbf{44} (2003), 65--84.

\bibitem{CaroKlostermeyerGoldwasser2001}
Y.~Caro, W.~F.~Klostermeyer, and J.~L.~Goldwasser,
\emph{Odd and residue domination numbers of a graph},
Discuss.\ Math.\ Graph Theory \textbf{21} (2001), no.~1, 119--136.

\bibitem{CaroKlostermeyerYuster2005}
Y.~Caro, W.~F.~Klostermeyer, and R.~Yuster,
\emph{Connected odd dominating sets in graphs},
Discuss.\ Math.\ Graph Theory \textbf{25} (2005), no.~3, 225--239.

\bibitem{GiffenParker2013}
A.~Giffen and D.~B.~Parker,
\emph{On generalizing the ``Lights Out'' game and a generalization of parity domination},
Ars Combin.\ \textbf{111} (2013), 273--288.

\bibitem{HunzikerMachiaveloPark2004}
M.~Hunziker, A.~Machiavelo, and J.~Park,
\emph{Chebyshev polynomials over finite fields and reversibility of $\sigma$-automata on square grids},
Theoret.\ Comput.\ Sci.\ \textbf{320} (2004), no.~2--3, 465--483.

\bibitem{Sutner1989}
K.~Sutner,
\emph{Linear cellular automata and the Garden-of-Eden},
Math.\ Intelligencer \textbf{11} (1989), no.~2, 49--53.

\end{thebibliography}
\end{document}